\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Convex polygonal arcs with prescribed steps]{Convex polygonal arcs with prescribed step lengths\\ in arbitrary dimension}
\begin{abstract}
We determine the largest hull volume of a convex polygonal arc
with any given ordered list of positive step lengths in Euclidean
space. The optimizing arc is unique up to isometry for that order.
The value is symmetric in the lengths and is given by a strictly
convex minimization modulo a common scale. The key point is that
the square of the signed sum of maximal minors is a quadratic form
in the minors, with a nonnegative matrix. Its Perron vector is
decomposable and has strictly positive coordinates. We also give
a spectral formula using one scalar equation per frequency pair.
\end{abstract}
\maketitle

\section{Introduction}

Fix $n\ge d\ge2$ and lengths $l_i>0$. A polygonal arc in $\R^d$
starts at the origin and takes successive steps $a_1,\ldots,a_n$
with $\|a_i\|=l_i$. We call the arc nonnegative convex if the
affine determinants on increasing lists of $d+1$ vertices are
nonnegative, with some positive. Let $C_d(l)$ be the maximum volume
of its convex hull among injective arcs in this class. Reflection
allows the opposite orientation as well.

The classical equal-step problem goes back to Nudel'man \cite{N}.
Gori \cite[Conjecture 1.9]{G} asks whether a maximizing connected
system of segments can always be chosen to be a convex arc.
See also \cite[Section II.4]{K}. We solve the optimization
on the convex side of this comparison. In particular there is
no need to search among orders of the lengths. The result extends
the spatial calculation in \cite{S} by replacing the planar
midpoint construction with a positivity argument in exterior
algebra.

For a positive vector $r$ define $K(r)$ to have entries $r_i r_j$
above its diagonal, zero on the diagonal and $-r_i r_j$ below.
For $d$ even put $L=K(r)$. For $d$ odd put $L=K(1,r)$, adjoining
one new first coordinate denoted by $0$. In either case define
\begin{equation}\label{compound}
 B(r)_{IJ}=\det L_{I^+,J^+},\qquad |I|=|J|=d,
\end{equation}
where $I^+=I$ for even $d$ and $I^+=\{0\}\cup I$ for odd $d$.
Use increasing order throughout. Put $H(r)=\sqrt{\lambda_{\max}(B(r))}$.

\begin{theorem}\label{main}
For every positive list,
\begin{equation}\label{minimum}
 d!\,C_d(l)=\min_{r_i>0,\ \sum l_i^2/r_i^2=d} H(r).
\end{equation}
There is a unique minimizing vector, and the maximizing convex arc
is unique up to isometry for its prescribed order. Every increasing
$d$-tuple of steps has positive determinant in the positive
orientation. The value is symmetric in the lengths.
\end{theorem}

The following formula avoids matrices indexed by subsets.
Let $m=\lfloor d/2\rfloor$. For $j=1,\ldots,m$ define $\mu_j>0$ by
\begin{equation}\label{phase}
 \sum_{i=1}^n\arctan(r_i^2/\mu_j)=
 \begin{cases}
 (j-\tfrac12)\pi & d\text{ even},\\
 j\pi & d\text{ odd}.
 \end{cases}
\end{equation}

\begin{theorem}\label{spectral}
One has
\[
 H(r)=
 \begin{cases}
 \prod_{j=1}^m\mu_j & d\text{ even},\\
 \|r\|\prod_{j=1}^m\mu_j & d\text{ odd}.
 \end{cases}
\]
\end{theorem}

For example, for $d=4$ one needs only the two phase levels
$\pi/2$ and $3\pi/2$, regardless of the number of steps.
For all $d$, the arc is recovered by taking the row space
determined by the top eigenvector of $B(r)$ and scaling the
columns of an orthonormal row basis by $r_i$.

\section{An even-minor property}

\begin{lemma}\label{steps}
Every even-order minor of $K(r)$ is nonnegative. Principal minors
of even order are positive. The minor is also positive when one
index of the column set is moved to a vacant adjacent position
to give the row set.
\end{lemma}
\begin{proof}
Positive row and column factors can be removed. Fix $s$ selected
columns and $s$ selected rows, with $s$ even and positive.
Write $u_k$ for the row of $k$ minus ones followed by $s-k$
plus ones, $0\le k\le s$. Each row of the submatrix is either
$u_k$ or, at an equality of indices, $(u_k+u_{k+1})/2$.
Expanding by rows gives a convex combination of determinants
with nondecreasing row labels. Indeed even the larger possible
label in one row is at most the smaller possible label in the
next row.

Repeated labels give zero. Using both endpoints also gives zero
since $u_0=-u_s$. Thus only the consecutive lists starting at
$0$ and $1$ can contribute. The first has determinant $2^{s-1}$
by subtracting the preceding column from each column, working
from right to left. The second matrix is the negative transpose
of the first and has the same determinant. In a principal minor
both choices occur. When a single row has moved one position
past a vacant index, its label is forced to one of its former
two choices and all other choices are unchanged. One positive
term therefore remains.
\end{proof}

Consequently $B$ is symmetric, nonnegative and irreducible with
positive diagonal. Indeed the graph on $d$-subsets linked by
vacant adjacent moves is connected, as one can move the entries
successively to the leftmost available positions. The extra
index for odd $d$ is held fixed. Perron--Frobenius gives a simple
largest eigenvalue strictly greater in absolute value than every
other eigenvalue, and a unit eigenvector $p$ with strictly positive
coordinates.

\section{The quadratic identity}

Let $X$ be any $d$ by $n$ real matrix. Write $z_I=\det X_I$
and $r_I=\prod_{i\in I}r_i$. Thus $z$ is a decomposable exterior
vector. Its squared norm is $\det(XX^t)$ by Cauchy--Binet.

\begin{lemma}\label{square}
For every such $X$ one has
\[
 \left(\sum_I r_I z_I\right)^2=z^tB(r)z.
\]
The positive Perron vector of $B(r)$ is decomposable.
\end{lemma}
\begin{proof}
For even $d$ put $Y=X$. For odd $d$ put $Y=\operatorname{diag}(1,X)$
with the distinguished coordinate first. The Pfaffian of every
increasing even principal submatrix of the unweighted skew sign
matrix is one. Expansion in the first row proves this by induction,
as the alternating sum of an odd number of ones is one. Scaling
therefore gives $\operatorname{Pf}(L_{I^+,I^+})=r_I$.
Expanding the Pfaffian of $YLY^t$ now yields
\[
 \operatorname{Pf}(YLY^t)=\sum_I r_I z_I .
\]
Indeed the Pfaffian of the pairings of the rows is alternating
multilinear in those rows, so its coordinate expansion uses precisely
the maximal minors of $Y$. In the odd case only sets containing
the first column contribute. Squaring and applying Cauchy--Binet
twice to $\det(YLY^t)$ proves the formula.

In even dimension $B$ acts by the exterior power of $K$ and hence
takes decomposable vectors to decomposable vectors or zero.
In odd dimension first wedge with the extra coordinate vector,
apply the $(d+1)$st exterior power of $L$, then contract with
the extra coordinate covector. These maps give exactly $B$.
Contraction preserves decomposability, as is seen by taking all
but one basis vector of a nonannihilated plane in the kernel of
the covector.

Start with a coordinate exterior vector and iterate $B$, normalizing
at each step. Its inner product with $p$ is positive, so the spectral
gap gives convergence to $p$. The set of decomposable unit vectors
is closed since it is the continuous image of the compact space of
orthonormal frames. This proves the second assertion.
\end{proof}

Thus the maximum of $|\sum_I r_I\det Q_I|$ over
orthonormal row frames $Q$ is $H(r)$. The maximizing oriented
frame with positive sum has minors precisely $p_I$, so its row
space is unique. In particular this optimization is unchanged
if one requires every increasing minor to be strictly positive.

\section{The frequency equations}

\begin{proof}[Proof of Theorem~\ref{spectral}]
For a skew matrix with positive frequency pairs
$\pm\mathrm i\mu_j$ in decreasing order of $\mu_j$, the largest
absolute Pfaffian on an orthonormal $2m$-frame is the product
of the first $m$ frequencies. Indeed the determinant of the
compression is bounded in absolute value by the norm of the
$2m$th exterior power, the product of the first $2m$ singular
values. Equality holds on the direct sum of the corresponding
real two-planes.

This applies directly to $K$ for even $d$. For odd $d$ the
first row of $L$ outside its diagonal is $r^t$. Choose all but
one vector in the $d$-frame perpendicular to $r$. Expansion along
the extra row gives the scalar product of the remaining vector
with $r$, times a Pfaffian of the compression of $K$ to the
other $2m$ vectors, up to sign. We may take the remaining vector
to be $r/\|r\|$. The maximum is therefore $\|r\|$ times the
product for $K$ compressed to $r^\perp$.

We compute both spectra. Take $\mu>0$ and write the eigenvector
equation as
\[
 Kz=\mathrm i\mu z+c r .
\]
In the even case $c=0$, and in the odd case $r^tz=0$.
Define $h_j=\sum_{k\ge j} r_kz_k-\sum_{k<j}r_kz_k-c$,
including $j=n+1$. Then
\[
 (\mathrm i\mu+r_j^2)z_j=r_j h_j,\qquad
 h_{j+1}=\frac{\mathrm i\mu-r_j^2}{\mathrm i\mu+r_j^2}h_j .
\]
The boundary condition is $h_{n+1}=-h_1$ in the even case and
$h_{n+1}=h_1$ in the odd case. Conversely start with $h_1=1$.
Using $h_j-h_{j+1}=2r_jz_j$ and the boundary condition recovers
the displayed definition of $h_j$ with $c=0$ or $-1$, respectively,
and gives a nonzero eigenvector. Every eigenspace in question is
one-dimensional over $\mathbb C$ because $h_1$ determines all
coordinates.

Each ratio has argument $2\arctan(r_j^2/\mu)$ in $(0,\pi)$.
The sum increases strictly from zero to $n\pi$ as $\mu$ decreases
from infinity to zero. The first $m$ admissible levels are exactly
twice the right sides of \eqref{phase}, all strictly below $n\pi$.
This proves the result.
\end{proof}

\section{Fitting the lengths}

\begin{proof}[Proof of Theorem~\ref{main}]
For step matrix $A$ the sum $\sum_I\det A_I$ equals
$d!$ times the hull volume of a nonnegative convex arc by
Nudel'man's formula \cite[Theorem 1.3]{G}. For any feasible $r$
let $D=\operatorname{diag}(r_i)$ and $X=AD^{-1}$. Then
$\operatorname{tr}(XX^t)=d$ and Lemma~\ref{square} gives
\[
 \left|\sum_I \det A_I\right|
 =\left|\sum_I r_I\det X_I\right|
 \le H(r)\sqrt{\det(XX^t)}\le H(r).
\]
The last inequality uses the arithmetic--geometric mean.

Since $r_i\ge l_i/\sqrt d$ and $H(r)\ge r_I$ for every $I$
by a coordinate frame, the objective grows without bound when
any coordinate tends to infinity. Thus a minimum exists. The
frequency equations give smoothness by implicit differentiation.

At a minimizer let $Q$ have orthonormal rows and minors $p_I$.
Write $q_i$ for its $i$th column. We claim
\begin{equation}\label{gradient}
 \frac{\partial\log H}{\partial\log r_i}=\|q_i\|^2 .
\end{equation}
Replace $r_i$ by $e^t r_i$, giving $r(t)$. The function
$\sum_I r(t)_I\det Q_I$ touches $H(r(t))$ from below at zero.
It also equals $\sum_I r_I\det Q(t)_I$ for $Q(t)$ obtained by
scaling column $i$ by $e^t$. Hence it touches from below
\[
 H(r)\sqrt{\det(Q(t)Q(t)^t)}
   =H(r)\sqrt{1+(e^{2t}-1)\|q_i\|^2}.
\]
Equating derivatives proves \eqref{gradient}. Lagrange multipliers
in logarithmic variables give $\|q_i\|^2=2\alpha l_i^2/r_i^2$.
Summing shows $2\alpha=1$. Thus $A=QD$ has the prescribed lengths
and attains equality in both bounds.

All increasing step minors are positive. Each increasing affine
vertex determinant expands as a sum of step minors by taking the
successive blocks between chosen vertices. The path is injective
as well. A repeated point would give a strictly positive dependence
on an interval of steps. All steps are independent in
every such interval of size at most $d$, by extending to a basis.
For a longer interval the determinant functional using its first
$d-1$ steps in the first slots vanishes on those steps and is
positive on every later step of the interval. This excludes the
dependence.

For uniqueness put $x_i=\log r_i$. By homogeneity the problem
is equivalent to minimizing
\[
 \log H(e^x)+\frac d2\log\left(\frac1d
             \sum_i l_i^2 e^{-2x_i}\right)
\]
modulo translations by a constant vector. The first term is a
supremum over frames with positive minors of logarithms of
positive sums of exponentials of linear functions. It is convex
by H\"older's inequality. The second term is strictly convex
modulo common translations by the equality condition in the same
inequality. Normalization therefore selects a unique $r$.
Any maximizing arc must have $XX^t=I$ and the same oriented
row space by equality in the two bounds. Two orthonormal row
bases differ by an ambient orthogonal transformation, proving
uniqueness. Finally Theorem~\ref{spectral} makes the symmetry
in the lengths explicit.
\end{proof}

\section{Consequences and scope}

For equal lengths $l_i=L$ the minimizing vector is constant by
uniqueness and symmetry, with $r_i=L\sqrt{n/d}$. In particular
\[
 d!\,C_d(L,\ldots,L)=
 L^d(n/d)^{d/2}
 \begin{cases}
 \displaystyle\prod_{j=1}^m\cot\frac{(2j-1)\pi}{2n},
       &d=2m,\\[6pt]
 \displaystyle\sqrt n\prod_{j=1}^m\cot\frac{j\pi}{n},
       &d=2m+1 .
 \end{cases}
\]
In the plane \eqref{phase} gives the familiar semicircle
construction. In four dimensions, for example, $n=7$ gives
$24C_4(1,\ldots,1)=(7/4)^2\sqrt7\cot(\pi/7)$ by the complementary
identity below.

\begin{corollary}
Denote $H$ in dimension $d$ by $H_d$. For $2\le d\le n-2$,
\[
 H_d(r)=\left(\prod_i r_i\right) H_{n-d}(r^{-1}),
 \qquad r^{-1}=(1/r_1,\ldots,1/r_n).
\]
\end{corollary}
\begin{proof}
Complete a maximizing orthonormal frame to an orthogonal matrix.
Its complementary minors agree up to the checkerboard signs
$(-1)^{\sum_{i\in I}i}$ and one common sign. Multiply alternate
columns of the complementary frame by $-1$ and orient its rows
to make the minors positive. The two weighted sums then agree
up to the stated factor since $r_I=(\prod_i r_i)/r_{I^c}$.
Applying the same argument in reverse gives equality.
\end{proof}

For Gori's question the remaining inequality is now explicit.
If $r$ is the minimizing tuple, it suffices to bound $d!$ times
the hull volume of every connected placement by $H_d(r)$.
The quadratic identity in Lemma~\ref{square} uses signed minors
of one step matrix. Taking absolute values term by term breaks
the identity, and connected placements need not have this
signed volume formula. Thus the transition from a convex arc to
arbitrary connected systems requires a separate argument. The boundary case $n=d+2$ is established in \cite{coranktwo}, while \cite{counterexample} shows that the general comparison is false for $d\ge4$ and $n\ge d+3$.

\medskip
\noindent\textit{Formal verification.}
The Lean file \texttt{Item20Arc.lean} proves nonnegativity of
every even minor of the unweighted skew sign kernel on two
strictly increasing lists of natural indices. It includes the
two extreme determinants, the row averaging estimate and the
conversion from index comparisons to row labels. Positive scaling,
strictness for adjacent moves, the exterior algebra, spectral
and geometric arguments remain written proofs.

\section*{Research provenance}
Generative AI substantially assisted mathematical exploration, manuscript preparation and Lean formalization under the direction of Pragyaan Gaur. The nonnegativity lemma for even minors of the unweighted skew sign kernel has a supporting Lean proof. The exterior algebra, spectral, strictness and geometric arguments are written proofs. Independent mathematical review is pending. The source collection is available at \url{https://github.com/pragyaangaur/discrete-geometry} and its archived snapshot at \href{https://doi.org/10.5281/zenodo.25339315}{10.5281/zenodo.25339315}.

\end{document}